\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,microtype}
\usepackage[margin=1.04in]{geometry}
\usepackage{xcolor,etoolbox}
\usepackage[colorlinks=true,allcolors=blue!45!black,hypertexnames=false]{hyperref}
\makeatletter
\patchcmd{\@maketitle}{\null}{\relax}{}{}
\patchcmd{\@maketitle}{\vskip 2em}{\vskip 0pt}{}{}
\patchcmd{\@maketitle}{\vskip 1.5em}{\vskip .6em}{}{}
\patchcmd{\@maketitle}{\vskip 1em}{\vskip .35em}{}{}
\makeatother
\allowdisplaybreaks
\hypersetup{pdftitle={An envelope criterion for ratios of iterated partial sums},pdfauthor={Christopher D. Long}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\C}{\mathbb C}
\newcommand{\s}[1]{^{(#1)}}
\title{An envelope criterion for ratios of iterated partial sums}
\author{Christopher D. Long}
\date{27 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For the $k$-fold partial sums $S_k(n)$ of a sequence with $a_1>0$ and $0\le a_n\le n^{k-1}$, we characterize the functions $f$ for which $\sum_{a_n>0} f(S_k(n)/a_n)$ converges for every such sequence. The criterion is integrability of the decreasing envelope of $x^{1/k}|f(x)|$ near infinity against $dx/x$. Even for complex functions, universal convergence implies universal absolute convergence. Any unbounded multiplicative enlargement of the growth cap destroys the test. This extends Ferudun's characterization for second sums to higher orders.
\end{abstract}

\section{Results}
Fix an integer $k\ge1$. For a sequence $a=(a_n)_{n\ge1}$ put $a\s0_n=a_n$ and $a\s j_n=\sum_{\nu\le n}a\s{j-1}_\nu$.
Call $a$ \emph{admissible} if $a_1>0$ and $0\le a_n\le n^{k-1}$ for all $n$, and set
\[x_n=a\s k_n/a_n\in[1,\infty],\qquad x_n=\infty\text{ if }a_n=0 .\]
Hayman's problem \cite[Problem 7.31]{HL} is the case $k=2$, where $b_n=a\s1_n$, $c_n=a\s2_n$ and $x_n=c_n/a_n$.
Ferudun \cite[Theorems 1.1--1.3]{F} already obtained the second-order characterization for real functions, including a smooth counterexample and sharpness of the cap. His proof uses a logarithmic count and blocks of prescribed ratios. We develop these ideas for arbitrary depth, with the main extension at $k\ge3$.
Throughout $f:[1,\infty)\to\C$ is an \emph{arbitrary} function, $f(\infty)=0$, and
\[G(x)=\sup_{y\ge x}y^{1/k}|f(y)|\in[0,\infty].\]

\begin{theorem}\label{main}
The following are equivalent.
\begin{enumerate}
\item[(i)] $\sum_n f(x_n)$ converges for every admissible sequence.
\item[(i$'$)] $\sum_n |f(x_n)|<\infty$ for every admissible sequence.
\item[(ii)] $\displaystyle\int_{x_0}^\infty G(x)\,\frac{dx}x<\infty$ for some $x_0\ge1$.
\end{enumerate}
Moreover, if \textup{(ii)} fails, there is a sequence with $a_1=1$ and $0\le a_n\le1$ for which the partial sums of $\sum f(x_n)$ are unbounded.
\end{theorem}

\begin{corollary}\label{cor}
Let $k=2$ and let $f$ be positive. We include this case for comparison with \cite{F}.
\begin{enumerate}
\item[(a)] If $\sqrt x\,f(x)$ is non-increasing for large $x$, then $\sum f(c_n/a_n)<\infty$ for all admissible
sequences if and only if $\sum f(n^2)<\infty$.
\item[(b)] There is a positive non-increasing $f\in C^\infty$ with $\sum f(n^2)<\infty$ and an admissible
sequence with $\sum f(c_n/a_n)=\infty$.
\end{enumerate}
\end{corollary}

Part (a) contains the known case $f(x)=x^{-\alpha}$, $\alpha>\frac12$, and gives for instance
$f(x)=x^{-1/2}(\log x)^{-\beta}$ for large $x$ exactly when $\beta>1$. Its hypothesis is the analogue of the condition
``$xf(x)$ non-increasing'' in the related comparison of Borwein \cite{B} for $c_n/b_n$. See \cite[Section 8]{F} for the distinction between the hypotheses there and the formulation in \cite{HL}.

\begin{proposition}\label{sharp}
The growth condition is sharp: if $a_n\le n^{k-1}$ is relaxed to $a_n\le n^{k-1}\psi(n)$ with $\psi(n)\ge1$ unbounded, there is a sequence with
$1\le x_n\le2$ for infinitely many $n$, so $\sum f(x_n)$ diverges by the term test for every $f$ with $\inf_{[1,2]}|f|>0$.
\end{proposition}

\section{The counting lemma}
We use two elementary facts. First, splitting off the last term repeatedly,
\begin{equation}\label{T}
a\s k_n=a_n+T_n,\qquad T_n=\sum_{j=1}^k a\s j_{n-1}.
\end{equation}
Second, since the term $a_m$ enters $a\s k_n$ with weight $\binom{n-m+k-1}{k-1}\ge (n-m+1)^{k-1}/(k-1)!$,
\begin{equation}\label{low}
a\s k_n\ge \frac{(n-m+1)^{k-1}}{(k-1)!}\,a_m\qquad(m\le n).
\end{equation}

\begin{lemma}\label{key}
Let $a$ be admissible. For $X\ge1$ the set $S_X=\{n:x_n\le X\}$ is finite, and
\[\sum_{n\in S_X}x_n^{-1/k}\le A+B\log X,\]
where $A,B$ depend only on $k$ and $a_1$.
\end{lemma}
\begin{proof}
Write $\alpha=a_1\le1$. By the inequality of arithmetic and geometric means,
\begin{equation}\label{amgm}
x_n^{-1/k}=\prod_{j=1}^k\Bigl(\frac{a\s{j-1}_n}{a\s j_n}\Bigr)^{1/k}\le\frac1k\sum_{j=1}^k\frac{a\s{j-1}_n}{a\s j_n},
\qquad
\frac{a\s{j-1}_n}{a\s j_n}=1-\frac{a\s j_{n-1}}{a\s j_n}\le\log\frac{a\s j_n}{a\s j_{n-1}}\quad(n\ge2).
\end{equation}
Hence for $m<N$
\begin{equation}\label{tel}
\sum_{m<n\le N}x_n^{-1/k}\le\frac1k\sum_{j=1}^k\log\frac{a\s j_N}{a\s j_m}.
\end{equation}

\emph{Case $k=1$.} If $n\in S_X$ then $a\s1_n\le Xa_n\le X$, and $a_n\ge\alpha/X$; were $S_X$ infinite, $a\s1_n$
would be unbounded, a contradiction. With $N=\max S_X$, \eqref{tel} gives the bound $1+\log(X/\alpha)$.

\emph{Case $k\ge2$.} Let $m,n\in S_X$ with $m\le n/2$. By \eqref{low} with first index $1$,
$a_m\ge a\s k_m/X\ge\alpha m^{k-1}/((k-1)!\,X)$. By \eqref{low} again,
\[X n^{k-1}\ge Xa_n\ge a\s k_n\ge\frac{(n/2)^{k-1}}{(k-1)!}\,a_m\ge\frac{\alpha\,m^{k-1}n^{k-1}}{2^{k-1}(k-1)!^2X},\]
and therefore $m\le M:=2\bigl((k-1)!^2X^2/\alpha\bigr)^{1/(k-1)}$. Consequently, if $S'=S_X\cap(M,\infty)$ is non-empty and
$m=\min S'$, every $n\in S'$ satisfies $n<2m$. In particular $S_X$ is finite.

\emph{Indices $n\le M$.} As $\alpha\le a\s j_n\le n^{k-1+j}$, \eqref{tel} bounds their contribution by
$1+\frac1k\sum_{j}\bigl((k-1+j)\log M+\log\frac1\alpha\bigr)$, which is at most $A'+B'\log X$.

\emph{Indices in $S'$} (if any). Let $N=\max S'$. The terms $n=m$ and $n=N$ contribute at most $2$. For the others we use \eqref{tel}
on $m<n\le N-1$. By \eqref{T}, for $1\le j\le k$,
\[a\s j_{N-1}\le a\s k_N\le Xa_N\le XN^{k-1}\le X(2m)^{k-1},\qquad
a\s j_m\ge a_m\ge\frac{\alpha m^{k-1}}{(k-1)!\,X}.\]
The powers of $m$ cancel, and the contribution is at most $\log\bigl(2^{k-1}(k-1)!\,X^2/\alpha\bigr)$.
\end{proof}

\section{Proof of Theorem \ref{main}}
\subsection*{(ii) implies (i$'$) and hence (i)}
Increase $x_0$ so that $G(x_0)<\infty$. By Lemma \ref{key} only finitely many $n$ have $x_n\le x_0$, and $f$ is finite.
For the rest $|f(x_n)|\le G(x_n)x_n^{-1/k}$. Let $G_i=G(2^ix_0)$, and let $W_i$ be the sum of $x_n^{-1/k}$ over
$x_0<x_n\le2^{i+1}x_0$, with $W_{-1}=0$. Lemma \ref{key} gives $W_i\le A''+B''i$. By (ii) and monotonicity, $\sum G_i<\infty$ and
$iG_i\to0$. Summing by parts,
\[\sum_{x_n>x_0}|f(x_n)|\le\sum_{i\ge0}G_i(W_i-W_{i-1})=\sum_{i\ge0}(G_i-G_{i+1})W_i
\le A''G_0+B''\sum_{i\ge1}G_i<\infty.\]

\subsection*{(i) implies (ii)}
We build a sequence with $a_n\le1$ out of blocks on which $x_n$ is constant.

\begin{lemma}\label{block}
Let $a_1,\dots,a_N\in[0,1]$ with $a_1=1$, let $r\ge\max(4,N^2)$ and $X=r^k$. Define $a_n=T_n/(X-1)$ for
$N<n\le N+m$, where $m=\lfloor\frac r2\log\frac rN\rfloor$. Then $x_n=X$ and $0\le a_n\le1$ for these $n$. Moreover
$m\ge\frac18r\log r$ and $N+m\le r^2$.
\end{lemma}
\begin{proof}
By \eqref{T}, $x_n=1+T_n/a_n=X$. Let $\lambda=r/(r-1)$ and $\tilde a_n=\frac Nr\lambda^{n-N}$ for all $n\in\mathbb Z$. Summing
geometric series from $-\infty$ gives iterated sums $\tilde a\s j_n=r^j\tilde a_n$, so
$\tilde a\s k_n=X\tilde a_n$ and $\tilde a_n=\tilde T_n/(X-1)$. Since $a_n\le1$ for $n\le N$, for $1\le j\le k$ we have
$a\s j_N\le\binom{N+j-1}{j}\le N^j\le Nr^{j-1}=\tilde a\s j_N$. The recursion is monotone, so induction gives $a_n\le\tilde a_n$ for $N<n\le N+m$.
Because $\log\lambda\le\frac1{r-1}\le\frac2r$,
\[a_{N+i}\le\tfrac Nr e^{2i/r}\le1\qquad(i\le m).\]
As $N\le\sqrt r$, $\frac r2\log\frac rN\ge\frac r4\log r\ge1$, and $\lfloor y\rfloor\ge y/2$ for $y\ge1$.
Finally $N+m\le\sqrt r+\frac r2\log r\le r^2$.
\end{proof}

Divide the complex plane into four sectors of angle $\pi/2$ centered on the coordinate rays (assign boundaries arbitrarily). Put $g_j(x)=|f(x)|$ when $f(x)$ belongs to sector $j$, and zero otherwise. As $G$ is the maximum of their four envelopes, failure of (ii) implies that one $g=g_j$ fails (ii) on every tail. Put $H(r)=\sup_{s\ge r}s g(s^k)$. Then $\int_{R}^\infty H\,\frac{dr}r=\infty$ for every $R\ge1$, so $H>0$ everywhere.
Start with $a_1=1$, $N_1=1$, $R_1=4$. Given $N_i$ and $R_i\ge\max(4,N_i^2)$, choose $r_i\ge R_i$ with
\[r_ig(r_i^k)\ge\tfrac12\min(1,H(R_i)),\]
apply Lemma \ref{block} with $N=N_i$, $r=r_i$, and set $N_{i+1}=N_i+m_i\le r_i^2$ and $R_{i+1}=r_i^4$. The $i$-th block contributes
\[m_ig(r_i^k)\ge\tfrac18(\log r_i)\,r_ig(r_i^k)\ge\tfrac1{16}\min(1,H(R_i))\log r_i .\]
If $H(R_i)\ge1$ for infinitely many $i$, the contributions are unbounded. Otherwise, for large $i$,
\[\int_{R_i}^{R_{i+1}}H\,\frac{dr}r\le H(R_i)\log\frac{r_i^4}{R_i}\le4H(R_i)\log r_i,\]
so the $i$-th contribution is at least $\frac1{64}\int_{R_i}^{R_{i+1}}H\,dr/r$, and these sum to $\infty$. In both cases
$\sum g(x_n)=\infty$. The chosen ratios have $g(r_i^k)>0$, so after a fixed rotation every summand from the blocks has real part at least $g(x_n)/\sqrt2$. This proves the assertion. \qed

\section{Proofs of Corollary \ref{cor} and Proposition \ref{sharp}}
(a) For large $x$, $G(x)=\sqrt x f(x)$, so $\int^\infty G\,\frac{dx}x=\int^\infty x^{-1/2}f(x)\,dx=2\int^\infty f(t^2)\,dt$. Also $f$
is eventually non-increasing, so this is finite exactly when $\sum f(n^2)<\infty$.

(b) Let $r_j=2^{2^j}$, so that $r_j^2=r_{j+1}$. Put $f_0(x)=2^{-j}/r_j$ for $r_j<x\le r_j^2$, $j\ge1$, and $f_0(x)=\frac12$
for $x\le4$. This is non-increasing. At most $\sqrt2\,r_j$ integers $n$ have $r_j<n^2/2\le r_j^2$, so $\sum f_0(n^2/2)<\infty$.
On $(r_j,r_j^2]$ we have $G_0(x)\ge r_jf_0(r_j^2)=2^{-j}$, hence
$\int_{r_j}^{r_j^2}G_0\frac{dx}x\ge2^{-j}\cdot2^j\log2=\log2$ for every $j\ge1$ and $\int^\infty G_0\frac{dx}x=\infty$.
Take a smooth $\psi\ge0$ supported in $(\frac12,1)$ with $\int\psi=1$, and let $f(x)=\int f_0(xu)\psi(u)\,du$. Then $f$ is positive, $C^\infty$ and
non-increasing, and $f_0(x)\le f(x)\le f_0(x/2)$. So $\sum f(n^2)<\infty$ while condition (ii) fails for $f$, and Theorem \ref{main} applies.

For Proposition \ref{sharp}, let $a_n=0$ except $a_1=1$ and $a_{n}=n^{k-1}\psi(n)$ on a sparse set $\{n_1<n_2<\cdots\}$. With
$n_1,\dots,n_{i-1}$ fixed, the previous terms give $T_n=O(n^{k-1})$ until the next insertion. Thus we can choose $n_i$ with $\psi(n_i)$ large enough that $T_{n_i}\le n_i^{k-1}\psi(n_i)$, and then
$x_{n_i}=1+T_{n_i}/a_{n_i}\le2$. \qed

\section*{Acknowledgment of AI assistance}
Anthropic Claude developed the initial argument and draft. OpenAI ChatGPT reviewed the proof, developed the refinements and revised the text.

\end{document}